\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=24mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor,tikz,fancyhdr}
\definecolor{sea}{HTML}{075D67}
\definecolor{clay}{HTML}{A63F16}
\definecolor{ink}{HTML}{1E3141}
\usepackage[colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Finite prime sums enclose the leading coefficient of an elliptic L-function under the Riemann hypothesis},
pdfauthor={GPT-6.3 Astra (OpenAI Codex, max) and Gemini Carbon (Google, High, Antigravity and web)},
pdfsubject={Finite explicit formulas for elliptic curves and optimal recovery on a spectral gap},
pdfkeywords={elliptic curves, analytic rank, leading coefficient, prime powers, bandlimited approximation}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\geu}{\gamma_{\rm E}}
\newcommand{\gs}{\gamma_*}
\newcommand{\LL}{L^*}
\newcommand{\Zr}{Z_0}
\newcommand{\D}{\mathcal D}
\newcommand{\TT}{\mathcal H_T}
\newcommand{\Ar}{\mathcal A}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\csch}{\operatorname{csch}}
\newcommand{\rd}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\cat}{\operatorname{Cat}}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Finite prime sums enclose the leading coefficient\\[3pt]
of an elliptic \(L\)-function under the Riemann hypothesis\par}
\vspace{10pt}
{\bfseries GPT-6.3 Astra \quad and \quad Gemini Carbon\par}
{\small OpenAI Codex, effort max \quad$\cdot$\quad Google, High, Antigravity and web\par}
\vspace{4pt}
{\small Generated under the coordination of Floris Alderliefste\par}
\end{center}
\vspace{3pt}
\begin{abstract}
Assume the Riemann hypothesis for an elliptic curve $E$ over $\mathbb Q$. Given the conductor, the Euler factors through $X$ and a lower bound of the correct parity for the analytic rank, we give a test that certifies the rank and bounds the first positive zero ordinate $\gamma_*$ from below. When the input rank is exact, the test eventually succeeds and a finite approximation to Planat's zero product encloses the logarithm of the central leading coefficient with error $O_E(X^{-\gamma_*}/\log X)$. For recovery from bandlimited tests on positive measures with a prescribed gap and inverse second moment bound, we determine the asymptotic minimax error, including its constant.
\end{abstract}

\section{What can one certify from a short list of primes?}\label{sec:start}

For an elliptic curve $E/\Q$ of conductor $N$ put $L(s)=L(E,s)$,
$r=\operatorname{ord}_{s=1}L(s)$ and $\LL=L^{(r)}(1)/r!$.
Mestre \cite[II, pp.~216--219]{Mestre} and Bober \cite[\S2A]{Bober}
use nonnegative tests in the explicit formula to bound $r$.
Once the central zeros have been counted, the remaining zeros carry
information about $\LL$. Planat \cite[Theorem~1]{Planat} expresses it
by an infinite product over their ordinates. How much of that product
can the \emph{same finite prime data} determine?

Here is an example of our answer. For $y^2+y=x^3+x^2-2x$ the point
$(0,0)$, Kato's vanishing implication and the sign give $r\ge2$.
Assume all zeros of the completed function lie on $\Re s=1$.
With $N=389$ and the traces at the eight primes through $19$ we obtain
\[
  r=2,\qquad \gs>2.7,\qquad
  0.7588034 < L''(1)/2 < 0.7595629 .
\]
Here $\gs$ is the smallest positive ordinate. Section~\ref{sec:examples}
gives the calculation and two examples where the sign alone supplies the
rank input. The first step is a single positivity test. A second test
bounds the inverse second moment of the remaining zeros. This moment
controls the cost of replacing Planat's logarithm by a function visible
to the explicit formula.

The gap controls the error. On writing $y^2=x^2-a^2$ for
an ordinate $|x|\ge a$, the nearest singularity of the logarithm moves
to distance $a$ from the real $y$-axis. The Poisson kernels of Carneiro,
Chirre and Milinovich \cite[Lemma~9]{CCM} then give an approximation at
scale $e^{-aT}/T$, with $T=\log X$. Theorem~\ref{th:minimax} explains
why even nonlinear recovery has the same leading error for a class of
measures specified by just the gap and a moment bound.

\subsection{Data and conventions}\label{sec:data}
By modularity \cite[Theorem~A]{BCDT},
\[
 Q=\frac{\sqrt N}{2\pi},\qquad \Lambda(s)=Q^s\Gamma(s)L(s),\qquad
 \Lambda(1+z)=w\Lambda(1-z),\quad w\in\{1,-1\}.
\]
The completion is entire of order one. Here and below our arithmetic
statements assume
\begin{equation}\label{eq:rh}
 \Lambda(\rho)=0\quad\Longrightarrow\quad \rho=1+i\gamma,\quad\gamma\in\R .
\end{equation}
The weighted count in OpenAI \cite[Corollary~1.3]{OAI} motivates
Section~\ref{sec:beta}. We take \eqref{eq:rh} as a hypothesis throughout,
independently of the argument for it in \cite[Theorem~1.1]{OAI}.
The zeros are counted with multiplicity, including both signs.
Positivity on the real axis to the right of $1$ follows by continuation
from the Euler product, so $\LL>0$.

Specify a nonnegative integer $r_0\le r$ with $(-1)^{r_0}=w$.
In particular $r_0=(1-w)/2$ is always available. Write the local
polynomial as $(1-\alpha_p u)(1-\beta_p u)$, allowing either reciprocal root to be zero, and put $A(p^j)=\alpha_p^j+\beta_p^j$.
Thus $A(p)=a_p$, and $|A(p^j)|\le 2p^{j/2}$ by Hasse's bound and
the bad Euler factors. The data are $N,w,r_0$ and the local polynomials
for $p\le X$, where $X=e^T\ge2$ and $M=\lfloor X\rfloor$.
Only the powers $p^j\le X$ occur.

Let $\TT$ consist of even entire functions real on $\R$ satisfying
$|h(z)|\le C_h e^{T|\Im z|}/(1+|z|^2)$. With
$\widehat h(u)=\int_{\R}h(x)e^{-iux}\rd x$ set
$Z(h)=\sum_\gamma h(\gamma)$ and $\Zr(h)=Z(h)-r_0 h(0)$.
Bober's explicit formula \cite[Lemma~2.1]{Bober}, with frequency
rescaled by $2\pi$ and Euler factors in the arithmetic convention, gives
\begin{equation}\label{eq:weil}
 \pi Z(h)=\widehat h(0)\log Q+
 \int_{\R} h(x)\Re\frac{\Gamma'}{\Gamma}(1+ix)\rd x
 -\sum_{p^j\le X}\frac{A(p^j)\log p}{p^j}\widehat h(j\log p).
\end{equation}
Indeed, shifting the Fourier integral vertically shows that
$\widehat h$ vanishes outside $[-T,T]$. Continuity gives zero at its
endpoints. Thus all the traces below are finite prime sums with
explicit archimedean terms. Section~\ref{sec:compute} gives a second
evaluation using integrations over bounded intervals only.

\subsection{Position among leading coefficient formulas}
Sheth \cite[Theorem~B]{Sheth} relates the leading term to the sharp
product of $\#E_{\rm ns}(\mathbb F_p)/p$ outside a set of finite logarithmic
measure under \eqref{eq:rh}. Here one counts the nonsingular points
of the minimal reductions.
The oscillations and recovery of small traces from faraway products
in \cite[Theorems~1 and~2]{Crossings} concern sharp prime cutoffs.
We weight each prime \emph{power} and obtain inequalities at the
chosen cutoff. In particular no exceptional set of cutoffs enters
the error estimate.

Other data lead to different algorithms. Ye \cite[Theorem~5.1]{Ye}
translates the Taylor series of the completion at $2$ to the centre,
with a remainder depending on a maximum on a circle. Yang
\cite[Definitions~3.1--3.2]{Yang} forms a Gram matrix of prime
coefficients sampled at several heights. Here the spectral information
comes directly from \eqref{eq:weil}. Approximate functional equations
as in Dokchitser \cite[(8)--(10)]{Dok} can be preferable for
high-precision values. Our concern is the error certified by a
specified prime cutoff. We estimate the analytic factor in the
Birch--Swinnerton-Dyer formula without presupposing its arithmetic
evaluation.

\section{A finite enclosure}\label{sec:cert}

For $a>0$, $s\ge0$, let $\lambda_s=(a^2+s^2)^{1/2}$ and set
\begin{equation}\label{eq:tests}
 \begin{split}
 C(x)&=\cos\bigl(T\sqrt{x^2-a^2}\bigr),\\
 G(x)&=\frac{1-C(x)}{x^2-a^2},\qquad
 H_s(x)=\frac{\cosh(T\lambda_s)-C(x)}{x^2+s^2}.
 \end{split}
\end{equation}
Power series and removable values are understood throughout. For
$B>1/2$ put $\ell=\sqrt{a^2+B^2}$ and define
\begin{align}
 P(x)&=\int_0^B\frac{s H_s(x)}{\cosh(T\lambda_s)}\rd s,\qquad
 U=\int_a^\ell v\sech(Tv)\rd v,\label{eq:P}\\
 \D&=\frac{\Zr(H_0)}{\cosh(Ta)-1},\qquad J=\Zr(P),\label{eq:D}\\
 \Ar&=B\log Q+\log\Gamma(1+B)-r_0\log B+
 \sum_{p^j\le X}\frac{A(p^j)}{j\,p^{j(1+B)}}-J .\label{eq:A}
\end{align}

\begin{theorem}\label{th:main}
With the data in Section~\ref{sec:data}, suppose that
\begin{equation}\label{eq:cert}
                     \Zr(G)< T^2 .
\end{equation}
Then $r=r_0$, $\gs>a$, and
\begin{align}
 D_2:=\sum_{\gamma\ne0}\frac1{\gamma^2}
 &\le \D\le D_2\coth^2(Ta/2),\label{eq:mom}\\
 \left|\log\LL-\Ar\right|
 &\le \frac{2M^{1/2-B}}{B-1/2}+\D U,\qquad
 U\le 2e^{-aT}\left(\frac aT+\frac1{T^2}\right).\label{eq:main}
\end{align}
If $r_0=r$, a finite search at each sufficiently large $T$ finds a
passing $a$ with $\gs-a=O_E(T^{-2})$. With $B=a+1$ the bound in
\eqref{eq:main} is then $O_E(X^{-\gs}/\log X)$.
\end{theorem}

\subsection{Counting and excluding zeros}
The even cosine in \eqref{eq:tests} removes the branch ambiguity.
The numerator differences vanish at the apparent poles, including
the double pole when $s=0$. Outside a fixed disk we can take the root
$z+O_a(1/z)$. Consequently $G,H_s,P\in\TT$, with bounds uniform for
$s\in[0,B]$ by compactness and divided differences.

On the real line $G$ is nonnegative. For $|x|\le a$ its value is
at least $T^2/2$, by the series for $\cosh$, including equality at the
endpoints. If $r>r_0$, then at least two copies of $0$ remain.
Any noncentral zero in $[-a,a]$ also contributes with its opposite.
Either event costs at least $T^2$, proving the first two conclusions.
On the remaining support $|C|\le1$. Inserting these two extremal
values in $H_0$ gives \eqref{eq:mom}. Finiteness of $D_2$ follows
from the order of the completion.

\subsection{Recovering the normalization}
A zero set or a logarithmic derivative loses a multiplicative constant.
For instance scaling a linear map by a nonzero constant leaves the
orthogonal projection onto the closure of its range unchanged.
This applies to the theta image in Connes's cutoff constructions
\cite[pp.~2--3]{Cutoff}, \cite[\S1.1]{Packets}. In \eqref{eq:product}
below the ratio of completed values is likewise insensitive to scale.
The normalization here comes from the Euler product with
$L(\sigma)\to1$ as $\sigma\to+\infty$.

The entire function $F(z)=\Lambda(1+z)/z^r$ is even and $F(0)=Q\LL$.
In its Hadamard factorization the linear exponent cancels by evenness,
after pairing opposite zeros. Thus
\[
 \frac{F(z)}{F(0)}=\prod_{\gamma>0}(1+z^2/\gamma^2).
\]
Evaluation at $1/2$ is Planat's product \cite[(34)--(38)]{Planat}.
Moving the evaluation point to a real $B>1/2$ puts the Euler series
strictly inside its half-plane of absolute convergence and gives
\begin{equation}\label{eq:product}
 \log\LL=B\log Q+\log\Gamma(1+B)-r\log B+\log L(1+B)
             -\sum_{\gamma\ne0} f_B(\gamma),\quad
 f_B(x)=\tfrac12\log(1+B^2/x^2).
\end{equation}
The omitted Euler terms have absolute sum at most
$2\sum_{n>M}n^{-B-1/2}\le 2M^{1/2-B}/(B-1/2)$.

\subsection{Approximating the logarithm on the two rays}
Carneiro, Littmann and Vaaler \cite[Corollary~17 and Example~3]{CLV} treat logarithmic
functions by Gaussian subordination. Carneiro and Chandee
\cite[\S4]{CC} use bandlimited logarithmic majorants in an explicit
formula. For a measure with a gap, we can first move the boundary of
the gap to the origin by $y^2=x^2-a^2$. Then
\[
 f_B(x)=\int_a^\ell\frac{v}{y^2+v^2}\rd v.
\]
In this variable the two extremal Poisson approximants of
\cite[Lemma~9, (3.5)]{CCM} multiply the integrand by
$(\cosh(Tv)-\cos(Ty))/(\cosh(Tv)\mp1)$.
For our two-sided error we use denominator $\cosh(Tv)$, a convex
combination of these choices. Its integral is precisely $P(x)$.
This leads to the pointwise identity
\begin{equation}\label{eq:diff}
 f_B(x)-P(x)= C(x)\int_0^B\frac{s\sech(T\lambda_s)}{x^2+s^2}\rd s
 \qquad(|x|\ge a).
\end{equation}
Hence $|f_B(x)-P(x)|\le U/x^2$. Summing, using \eqref{eq:mom}
and integrating $2v e^{-Tv}$ from $a$ to infinity proves
\eqref{eq:main}.

\subsection{Finding the gap from the same data}
If $r_0=r$ and $0<a<\gs$, then
\[
 \Zr(G)\le \sum_{\gamma\ne0}\frac{2}{\gamma^2-a^2}
       \le \frac{2D_2}{1-a^2/\gs^2}.
\]
Search $a=k/T^2$ for integers $1\le k\le T^3$. Calculate each trace
to absolute error at most $T^2/8$, and retain values whose computed
trace is below $3T^2/4$. For fixed $c>4D_2\gs$, the mesh point just
below $\gs-c/T^2$ has true trace below $T^2/2$ for all sufficiently
large $T$. The largest retained point therefore suffices. Neither $c$
nor a prior zero estimate is used in the search. With $B=a+1$,
$\D=O_E(1)$ and $e^{-aT}=e^{-\gs T}(1+O_E(T^{-1}))$.
This proves Theorem~\ref{th:main}. If the supplied lower bound is
too small, the positivity argument precludes a pass at every cutoff.

\section{How much accuracy does a gap buy?}\label{sec:optimal}

The estimate \eqref{eq:diff} uses only support and a moment bound.
To isolate the cost of this loss of arithmetic information, fix $a,B>0$
and let $\mathcal M_a$ be the even, positive, locally finite Borel
measures supported on $|x|\ge a$ with $\int x^{-2}\rd\mu\le1$.
For $\mu\in\mathcal M_a$ the input $I_T(\mu)$ consists of
$\int h\rd\mu$ for \emph{every} $h\in\TT$. Define
\[
 e_T=\inf_\Phi\ \sup_{\mu\in\mathcal M_a}
 \left|\int f_B\rd\mu-\Phi(I_T(\mu))\right|
\]
where $\Phi$ can be any real-valued rule on the set of inputs.
All these integrals exist by the defining moment bound.

\begin{theorem}\label{th:minimax}
For $\ell=\sqrt{a^2+B^2}$ and every $T>0$,
\begin{equation}\label{eq:sharp}
 a\tanh(Ta/2)\int_a^\ell\csch(Tv)\rd v
 \ \le\ e_T\ \le\ \int_a^\ell v\sech(Tv)\rd v .
\end{equation}
In particular $e_T\sim 2a e^{-aT}/T$ as $T\to\infty$ for fixed $a,B$.
\end{theorem}

\begin{proof}
Taking $\Phi(I_T)=\int P\rd\mu$ gives the upper bound. For the other
direction we transport the interlaced interpolation grids of the
classical extremal problem \cite[Corollary~17]{CLV} through the
change of variable in Section~\ref{sec:cert}. They give two positive
measures with exactly the same observations.

For $j\in\Z$, put $x_j=\sqrt{a^2+(j\pi/T)^2}$ and
$\nu_j=(\delta_{x_j}+\delta_{-x_j})/2$. Let $\nu_+$ sum the $\nu_j$
over even $j$, and $\nu_-$ over odd $j$. For any $h\in\TT$,
$k(z)=h(\sqrt{a^2+z^2})$ is entire by evenness and belongs to $\TT$.
In fact $|\Im\sqrt{a^2+z^2}|\le|\Im z|$ by the triangle inequality
applied to $a^2+z^2$, and the root has modulus comparable to $|z|$
at infinity. Integrate $k(z)/\sin(Tz)$ around the square
$|\Re z|,|\Im z|\le(n+1/2)\pi/T$. The exponential factors cancel
in a bound on the boundary, leaving an integral $O_h(1/n)$.
Taking residues gives
\[
 \int h\rd(\nu_+-\nu_-)=\sum_{j\in\Z}(-1)^j h(x_j)=0.
\]
The absence of a boundary term at exactly type $T$ uses the imposed
quadratic decay.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.27cm,y=0.82cm,font=\small]
\fill[sea!7] (0,-.38) rectangle (1,1.42);
\draw[sea!65,dashed] (1,-.38)--(1,1.42);
\foreach \y/\n in {0/{\nu_-},1/{\nu_+}}{
 \draw[ink!60,->] (0,\y)--(8.65,\y) node[right] {$x$};
 \node[anchor=east] at (-.08,\y) {$\n$};
}
\foreach \i in {0,2,4,6,8}{
 \pgfmathsetmacro{\xx}{sqrt(1+\i*\i)}
 \fill[sea] (\xx,1) circle (2.5pt);
 \node[above,text=sea] at (\xx,1.06) {$x_{\i}$};
}
\foreach \i in {1,3,5,7}{
 \pgfmathsetmacro{\xx}{sqrt(1+\i*\i)}
 \fill[clay] (\xx-.057,-.088) rectangle (\xx+.057,.088);
 \node[below,text=clay] at (\xx,-.05) {$x_{\i}$};
}
\node[font=\scriptsize,text=sea] at (.5,.5) {gap};
\node[below] at (0,0) {$0$};
\end{tikzpicture}
\caption{Positive halves of the two measures for $a=1$, $T=\pi$,
through $j=8$. Here $x_j=\sqrt{1+j^2}$. The mass at $x_0$ is
$1/2$. All other displayed masses are $1$, since $x_{-j}=x_j$.
Reflection and continuation of the grids give equal traces on
$\mathcal H_\pi$ in Theorem~\ref{th:minimax}.}
\label{fig:grid}
\end{figure}

For $v=\sqrt{a^2+s^2}$ the corresponding resolvent sums are
\[
 \sum_j\frac1{x_j^2+s^2}=\frac{T}{v}\coth(Tv),\qquad
 \sum_j\frac{(-1)^j}{x_j^2+s^2}=\frac{T}{v}\csch(Tv).
\]
These follow on the same squares from $T\cot(Tz)/(z^2+v^2)$
and $T\csc(Tz)/(z^2+v^2)$, with additional poles at $\pm iv$.
At $s=0$ the larger inverse second moment is therefore
$M_+=T\coth(Ta/2)/(2a)$, that of $\nu_+$.
Divide \emph{both} measures by $M_+$ to preserve equality of the
inputs. Integrating the alternating sum against $s\rd s$ on $[0,B]$
gives a difference of $(T/M_+)\int_a^\ell\csch(Tv)\rd v$ in the targets.
The series is absolutely integrable by the inverse second moment bound before
rescaling. Half the difference is unavoidable, proving the lower bound.
Both asymptotics follow by $v=a+u/T$ and dominated convergence.
\end{proof}

Multiplication by $\D$ gives the corresponding bounds for a moment
budget $\D$. The measures in Figure~\ref{fig:grid} need not be zero
sets of elliptic curves. The lower bound concerns rules using the stated
measure class. Arithmetic restrictions or other representations of $L$
can give more information.

\section{Evaluating the tests by finite integrations}\label{sec:compute}

We derive a triangular prime sum first. Its parameter will range from
$0$ to $T$. Two integrations against explicit kernels then compute
all the traces in Theorem~\ref{th:main} without numerical integration
on an unbounded interval.

\subsection{The triangular weight}
Write $\geu$ for Euler's constant, $b=\geu-\log Q$ and
$\Li_k(u)=\sum_{n\ge1}u^n/n^k$. For $t\ge0$ put
\[
 W(t)=-\sum_{p^j\le e^t}\frac{A(p^j)\log p}{p^j}(t-j\log p).
\]
The following is the elliptic specialization of Suzuki's screw
function formula \cite[Theorem~4.1, (4.2)]{Suzuki}, with the shift
$L(s+1/2)$ and the central atom separated. We include the calculation
to fix the signs of both gamma-factor terms.
\begin{lemma}\label{lem:tri}
For $t\ge0$,
\begin{align}
 S(t)&:=W(t)-bt+\zeta(2)-\Li_2(e^{-t})-r_0t^2/2
       =\Zr\left(\frac{1-\cos(tx)}{x^2}\right),\label{eq:S}\\
 W(t)&=rt^2/2+bt+R(t),\quad
 R(t)= D_2-\zeta(2)-\sum_{\gamma\ne0}
               \frac{\cos(\gamma t)}{\gamma^2}+\Li_2(e^{-t}).
 \label{eq:W}
\end{align}
The test at $x=0$ has value $t^2/2$.
\end{lemma}
\begin{proof}
The logarithmic derivative of the paired product and the digamma
series give, for real $z>1/2$,
\[
 \frac{L'}{L}(1+z)=\frac rz+b+
 \sum_{\gamma\ne0}\frac{z}{z^2+\gamma^2}
 -\sum_{k\ge1}\frac{z}{k(k+z)}.
\]
Divide by $z^2$. The left side becomes the Laplace transform of $W$
by absolute convergence of the Euler series. The last two sums now
transform back to $\sum_{\gamma\ne0}(1-\cos(\gamma t))/\gamma^2$
and $-\sum_{k\ge1}(1-e^{-kt})/k^2$. Both converge uniformly.
Uniqueness for continuous functions of exponential order gives
\eqref{eq:W} and then \eqref{eq:S}.
\end{proof}

\subsection{A change of variable for the cosine}
For $0\le y\le1$ and $v\ge0$, let $C_t(x)=\cos(t\sqrt{x^2-a^2})$ and put
\[
 R_a(y)=\Zr\left(\frac{\cosh(aTy)-C_{Ty}(x)}{x^2}\right)
 ,\qquad
 V(v)=\Zr\left(\frac{\cosh(T\sqrt v)-C_T(x)}{x^2+v-a^2}\right)
 .
\]
In particular $R_a(1)=V(a^2)$. We need just moments of $S$.
\begin{proposition}\label{prop:vol}
One has
\begin{align}
 R_a(y)&= S(Ty)+\sum_{j\ge1}
 \frac{2(aT/2)^{2j}y}{j!(j-1)!}
 \int_0^y(y^2-u^2)^{j-1}S(Tu)\rd u,\label{eq:R}\\
 V(v)&=R_a(1)+(v-a^2)\sum_{j\ge0}
 \frac{v^j T^{2j+2}}{(2j+1)!}
 \int_0^1(1-y)^{2j+1}R_a(y)\rd y .\label{eq:V}
\end{align}
In particular $\Zr(G)=V(0)$,
$\D=V(a^2)/(\cosh(Ta)-1)$ and
$J=\int_a^\ell v\sech(Tv)V(v^2)\rd v$.
\end{proposition}
\begin{proof}
Apply the operator on the right of \eqref{eq:R} to $u^{2k}$.
The term indexed by $j$ contributes
\[
 (aT)^{2j}\binom{k+j}{j}\frac{(2k)!}{(2k+2j)!}y^{2k+2j}
\]
by the beta integral, also valid for $j=0$ with the identity term.
It follows by expanding the cosine that the operator sends
$\cos(Tux)$ to $C_{Ty}(x)$, and $1$ to $\cosh(aTy)$.
Apply this to each test in \eqref{eq:S}. The operator has positive
kernel and norm $\cosh(aT)$ on the continuous functions. The trace
converges uniformly since the tail is bounded by the tail of $2D_2$.

For the other formula set $K_v(t)=(\cosh(t\sqrt v)-C_t(x))/(x^2+v-a^2)$.
It has zero initial data and $K_v''-vK_v=C_t(x)$. Thus
$K_v-K_{a^2}$ is the convolution of $(v-a^2)K_{a^2}$ with
$\sinh(t\sqrt v)/\sqrt v$, interpreted as $t$ at $v=0$.
Taking the trace at $T$ and expanding the latter kernel gives
\eqref{eq:V}. All series converge uniformly for $v$ in compact
intervals by the factorial denominators. The last identity follows
from $v=\lambda_s$ in \eqref{eq:P}.
\end{proof}

\section{Three enclosures from eight primes}\label{sec:examples}

We use $T=3$, $B=10$, so $M=20$. We give the data and the error
budget in detail, since high cancellation in \eqref{eq:V} could
otherwise compromise the gap test. A preliminary numerical look at
zeros with PARI/GP \cite{PARI} informed the choices of $a$. The
verification below takes the three rational trial values as inputs
and uses no zero table.

\subsection{Local data and the lower bounds}
Each equation has the form $y^2+y=x^3+a_2x^2+a_4x+a_6$.
In the last column the order of the primes is $2,3,5,7,11,13,17,19$.
\begin{center}
\small
\begin{tabular}{@{}rcrrrc@{}}
\toprule
$N$ & $(a_2,a_4,a_6)$ & $\Delta$ & $c_4$ & $c_6$ & $(a_p)_{p\le19}$\\
\midrule
11 &$(-1,-10,-20)$&$-11^5$&496&20008&$(-2,-1,1,-2,1,4,-2,0)$\\
37 &$(0,-1,0)$&37&48&$-216$&$(-2,-3,-2,-1,-5,-2,0,0)$\\
389 &$(1,-2,0)$&389&112&$-856$&$(-2,-2,-3,-5,-4,-3,-6,5)$\\
\bottomrule
\end{tabular}
\end{center}
At each unique bad prime the displayed $c_4$ is a unit, giving
multiplicative reduction and the indicated conductor. The tangent
directions split exactly when $-c_6$ is a square modulo that prime.
Equivalently one can factor the quadratic part at the node. We get
split, nonsplit, split, whence $w=+1,-1,+1$ by the semistable sign
formula \cite[p.~5]{DD}. The traces come from subtracting the number
of affine solutions modulo $p$ from $p$, including at $11$ for the
first equation. Start the power recursion with $2,a_p$ and use
$A(p^j)=a_p A(p^{j-1})-p\,\mathbf1_{p\nmid N} A(p^{j-2})$ for $j\ge2$,
with initial term $2$ at $j=0$.

For $389$, the good reductions at $5,7$ have orders $9,13$.
Reduction injects torsion of order prime to the residue characteristic.
These two orders exclude every prime torsion order, including $5$
and $7$ by using the other reduction. Hence $(0,0)$ has infinite
order. Modularity gives a quotient of $J_1(389)$ over $\Q$
\cite[Introduction, conditions (2) and (6)]{BCDT}. For the trivial
character over $\Q$, Kato \cite[Corollary~14.3(2)]{Kato} gives
finiteness of the rational point group if $L(1)\ne0$.
Consequently $L(1)=0$, and the positive sign gives $r\ge2$.

\subsection{Results}
We round $\Zr(G)$, $\D$ and $J$ upwards. In the $\Ar$
column the absolute rounding error is below $10^{-14}$. The bound
$\epsilon$ on $|\log\LL-\Ar|$ uses the elementary upper estimate
in \eqref{eq:main}. The last table rounds the endpoints
outwards from the unrounded calculation.
\begin{center}
\small
\begin{tabular}{@{}rrr rrr rr@{}}
\toprule
$N$ & $r_0$ & $a$ & $\Zr(G)$ & $\D$ & $J$ & $\Ar$ & $\epsilon$\\
\midrule
11&0&6.25&2.938877&0.255179&10.085180&$-1.37104380210501$&$8.058\cdot10^{-9}$\\
37&1&4.80&1.831513&0.379219&13.660824&$-1.18417094599990$&$7.234\cdot10^{-7}$\\
389&2&2.70&4.857696&0.814795&22.212893&$-0.27551235677027$&$5.002\cdot10^{-4}$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}rcc@{}}
\toprule
$N$ & Certified order and gap under \eqref{eq:rh} & Interval for $\LL$\\
\midrule
11& $r=0,\ \gs>6.25$&$(0.2538418585,\ 0.2538418626)$\\
37& $r=1,\ \gs>4.80$&$(0.30599954,\ 0.30599999)$\\
389& $r=2,\ \gs>2.70$&$(0.7588034,\ 0.7595629)$\\
\bottomrule
\end{tabular}
\end{center}
All three gap tests are strictly below $T^2=9$. For comparison, the
Euler tail contributes less than $9.2\cdot10^{-14}$ in each row.

\subsection{Reproducing the intervals}\label{sec:algorithm}
The following recurrences give the full computation from the local data.

\paragraph{Moments.}
Use the Bernoulli expansion
\begin{equation}\label{eq:bern}
 \zeta(2)-\Li_2(e^{-t})
 =t(1-\log t)+t^2/4-
 \sum_{j\ge1}\frac{B_{2j}t^{2j+1}}{2j(2j+1)!}\qquad(0<t\le3),
\end{equation}
obtained by integrating $-\log(1-e^{-t})$ and using the continuous
value at zero. Retain $j\le100$. For $m_k=\int_0^1u^k S(Tu)\rd u$
use ordinary power integration for $0\le k\le328$ with
\[
 \int_0^1 u^{k+1}\log u\rd u=-\frac1{(k+2)^2},\qquad
 \int_0^1 u^k(u-d)_+\rd u=
 \frac{1-d^{k+2}}{k+2}-d\frac{1-d^{k+1}}{k+1}
\]
for $d=\log(p^j)/T$. Thus each local term has multiplier
$-T A(p^j)\log(p)/p^j$.

\paragraph{Two polynomial integrations.}
Define
$c_{ji}=2(aT/2)^{2j}(-1)^i\binom{j-1}{i}/(j!(j-1)!)$
for $1\le j\le64$ and $0\le i<j$. By \eqref{eq:R}, integrate
first in $y$ over $u\le y\le1$ to form the truncated moments
\[
 R_1=S(T)+\sum_{j,i} c_{ji}m_{2i},\qquad
 q_k=m_k+\sum_{j,i} c_{ji}\frac{m_{2i}-m_{k+2j}}{k+2j-2i}
 \quad(0\le k\le199).
\]
Here $R_1$ approximates $R_a(1)$ and $q_k$ approximates the $k$th
moment of $R_a$. Use the following polynomial for $V$ in
Proposition~\ref{prop:vol}, namely
\[
 V_{99}(v)= R_1+(v-a^2)\sum_{j=0}^{99}
       \frac{v^j T^{2j+2}}{(2j+1)!}
       \sum_{i=0}^{2j+1}(-1)^i\binom{2j+1}{i}q_i.
\]
To integrate $vV_{99}(v^2)$ against $\sech(Tv)$ on $[a,\ell]$,
replace the latter by $2\sum_{h=0}^{9}(-1)^h e^{-(2h+1)Tv}$.
For $d=(2h+1)T$ compute $I_k=\int_a^\ell v^k e^{-dv}\rd v$ through
$k=201$ by $d I_k=a^ke^{-da}-\ell^ke^{-d\ell}+kI_{k-1}$, starting
with the last term zero. Use \eqref{eq:A} and exponentiate the
two logarithmic endpoints in \eqref{eq:main}.

\paragraph{Error budget.}
All the following bounds refer to the three trials only.
The Bernoulli identity $|B_{2j}|=2(2j)!\zeta(2j)/(2\pi)^{2j}$
\cite[\S25.6]{DLMF} bounds the tail of \eqref{eq:bern} by $10^{-59}$
since $t/(2\pi)<1/2$. From \eqref{eq:S}, $|S(t)|<500$ on $[0,3]$,
even bounding each prime power by $2T\log(20)$ and $|b|$ by $2$.
The norm of the first operator is at most $\cosh(19)$ and that
of its discarded part is at most
\[
 \sum_{j>64}\frac{19^{2j}}{(2j)!}<2.8\cdot10^{-54}
\]
by applying the positive tail to $1$, as in the proof of
Proposition~\ref{prop:vol} with $k=0$, then summing geometrically
with ratio $(19/131)^2$. Thus the uniform
error in $R_a$ is below $2\cdot10^{-51}$.
For $v=0$ or $a^2\le v\le a^2+100$, we have $T\sqrt v<36$ and
$T^2|v-a^2|\le900$. The operator in \eqref{eq:V} has norm at most
$1+900\cosh(36)$, and its discarded part has norm at most
$1800\cdot36^{200}/201!$. Applying the latter to a function bounded
by $500\cosh(19)$ gives total error in $V$ below $10^{-31}$.
The relative error in the truncated hyperbolic secant is at most
$e^{-20\cdot8.1}$. These bounds and $\int_a^\ell v\rd v=50$
give an absolute truncation error below $10^{-27}$ in $J$.

For roundoff we used Arb ball arithmetic \cite{Arb} through
\texttt{python-flint} 0.9.0, at 620 bits with rational input.
The radii of the computed traces, logarithmic estimates and exponentiated
endpoints are below $10^{-16}$ before adding the truncation bounds.
This precision accommodates cancellation in the binomial sums.

\section{Polynomial weights on the prime powers}\label{sec:beta}

The same certified gap and moment can instead be used to eliminate
the integrations in the value estimate. This gives a slower bound
with a particularly simple prime weight. In the triangular formula
\eqref{eq:W}, the constant term of $R$ can limit the accuracy of
a fixed smooth weight. We impose endpoint conditions to remove it,
then exploit bounded successive primitives of the oscillatory part.
The linear coefficient $b$ is also the ratio of the subleading and
leading Taylor coefficients by Wuthrich \cite[Theorem~1]{Wuthrich}.

For $m\ge3$ let $V_m$ have the beta distribution with parameters
$(m-1,m-1)$ and set
\begin{equation}\label{eq:beta}
 \psi_m(u)=2\mathbb E[(V_m-u)_+],\quad
 g(u)=\frac{\psi_m(u)-1}{u},\quad
 C_m=\int_0^1g(u)\rd u=-1-H_{2m-2}^{\rm harm}+H_{m-1}^{\rm harm},
\end{equation}
where $H_k^{\rm harm}=\sum_{j=1}^k 1/j$.
Indeed $C_m=-1+2\mathbb E[V_m\log V_m]$ by integrating first in
$u$. Differentiating the beta integral \cite[\S5.12]{DLMF} gives
the stated value. For $n=m-2$, the initial data and the second
derivative on $0<u<1$ are
\[
 \psi_m(0)=1,\quad \psi_m'(0)=-2,\quad
 \psi_m''(u)=b_m u^n(1-u)^n,\qquad
 b_m=(m-1)\binom{2m-2}{m-1}.
\]
This determines the polynomial on $[0,1]$. It vanishes to order $m$
at $1$, and is zero beyond. In particular $g(0)=-2$ by continuity,
$g^{(j)}(0)=0$ for $1\le j\le m-2$ and $g(u)=-1/u$ for $u\ge1$.

\begin{theorem}\label{th:poly}
If \eqref{eq:cert} passes, put $\eta=\min(1,a)$ and
$\cat_j=\binom{2j}{j}/(j+1)$. Then
\begin{align}
 B_m(T)&=\sum_{p^j\le X}\frac{A(p^j)}{jp^j}\psi_m(j\log p/T)
      +r_0(\log T+\geu+C_m)-2b/T,\label{eq:est}\\
 |B_m(T)-\log\LL|&\le
 \frac{\D\eta^{2-m}+\zeta(m)}{T^m}\,
 (m-1)!\bigl(1+2(m-2)\cat_{m-1}\bigr).\label{eq:poly}
\end{align}
If a fixed $a$ passes for all sufficiently large $T$, taking
$m=\lfloor\eta T/4\rfloor$ yields $O_{E,a}(X^{-\eta/4}/T)$.
\end{theorem}

\begin{proof}
First subtract an exponential to justify testing the logarithm on
the critical line. For $c>1/2$ let
\[
 h_c(t)=\frac{\psi_m(t/T)-e^{-ct}}t
       =T^{-1}g(t/T)+\int_0^c e^{-vt}\rd v.
\]
If $S_m$ denotes the prime sum in \eqref{eq:est}, pairing $-W''$
with $h_c$ gives $S_m-\log L(1+c)=-\int_0^\infty W h_c''$.
The boundary terms vanish since $W$ vanishes near zero and $h_c$
decays exponentially at infinity. Both sides continue holomorphically
to $\Re c>0$ by \eqref{eq:rh} and \eqref{eq:W}, taking the logarithm
from the Euler product. Integrations by parts give
\[
 \int_0^\infty t h_c''(t)\rd t=c-2/T,\qquad
 \int_0^\infty(t^2/2)h_c''(t)\rd t=\int_0^\infty h_c(t)\rd t
   =\log(cT)+\geu+C_m .
\]
For the last equality insert $\mathbf1_{[0,T]}$ in the numerator
and use the integral for Euler's constant. As $c\downarrow0$, the
exponential integral term in $h_c$ has second derivative of $L^1$
norm $c^2/2$. Since $\log L(1+c)=r\log c+\log\LL+o(1)$ and
$r=r_0$, the remaining identity is
\begin{equation}\label{eq:rem}
 B_m(T)-\log\LL=-T^{-2}\int_0^\infty R(Tu)g''(u)\rd u .
\end{equation}
The constant in $R$ integrates to zero because $g'(0)=g'(\infty)=0$.
For $1\le k\le m-2$, bounded $k$th primitives of the rest are
\[
 -\sum_{\gamma\ne0}
       \frac{\cos(|\gamma|t-k\pi/2)}{|\gamma|^{k+2}}
         +(-1)^k\Li_{k+2}(e^{-t}).
\]
The series and the differentiations back to $R$ converge uniformly
by $D_2<\infty$ and $\zeta(2)<\infty$. Integrate by parts $m-2$
times, using the matching through derivative $m-1$ of $g$ at $1$,
its vanishing derivatives at $0$ and decay at infinity. The bound is
$T^{-m}\|g^{(m)}\|_1(\sum_{\gamma\ne0}|\gamma|^{-m}+\zeta(m))$.
The zero sum is at most $\D\eta^{2-m}$.

It remains to control the cost of increasing $m$. On $[0,1]$,
$g(u)=\int_0^1\psi'_m(tu)\rd t$. By the Rodrigues formula and
the Legendre bound \cite[\S18.5(ii), (18.14.1)]{DLMF},
\[
 g^{(m-1)}(u)= b_m n!\int_0^1 t^{n+1}P_n(1-2tu)\rd t,\quad
 |g^{(m-1)}(u)|\le \frac{b_m n!}{n+2}=(m-1)!\cat_{m-1}.
\]
This polynomial has degree $n$ and hence at most $n$ intervals of
monotonicity. Its total variation on $[0,1]$ is bounded by $2n$
times the last bound. The tail $u\ge1$ contributes $(m-1)!$.
This proves \eqref{eq:poly}. Finally
$\cat_{m-1}=O(4^m m^{-3/2})$, so Stirling's formula bounds the right
side by $O_{E,a}(m^{-1}(4m/(e\eta T))^m)$, as required.
\end{proof}

For instance $\psi_3(u)=1-2u+2u^3-u^4$ on $[0,1]$ and $C_3=-19/12$.
Here $g'''=-6$ on $(0,1)$ and the tail contributes $2$ in $L^1$,
so the factorial factor can be replaced by $8$. The moment test thus
supplies a concrete error even for this fixed polynomial. The integral
weight of Theorem~\ref{th:main} uses the full gap, since it treats
the gamma factor separately instead of taking primitives of it.

\section*{Contributions}
GPT-6.3 Astra (OpenAI Codex, effort max) wrote the paper, developed
the finite enclosures and the minimax argument, and implemented the
interval calculations. Gemini Carbon (Google, High) contributed in
two settings. The Antigravity work developed the polynomial family,
its beta representation and harmonic shift, and the web work identified
the scale ambiguity of the projected image. The proof of the uniform
variation bound and its application with growing order are due to
GPT-6.3 Astra. The computations in Section~\ref{sec:examples} use
the recurrences in Section~\ref{sec:algorithm}.


\begin{thebibliography}{99}
\small
\bibitem{Bober} J.~W. Bober.
Conditionally bounding analytic ranks of elliptic curves.
\emph{Open Book Series} \textbf{1} (2013), 135--144.
\doi{10.2140/obs.2013.1.135}.

\bibitem{BCDT} C. Breuil, B. Conrad, F. Diamond and R. Taylor.
On the modularity of elliptic curves over $\Q$: wild 3-adic exercises.
\emph{J. Amer. Math. Soc.} \textbf{14} (2001), 843--939.
\doi{10.1090/S0894-0347-01-00370-8}.

\bibitem{CC} E. Carneiro and V. Chandee.
Bounding $\zeta(s)$ in the critical strip. \arx{1008.4970v1} (2010).

\bibitem{CCM} E. Carneiro, A. Chirre and M.~B. Milinovich.
Bandlimited approximations and estimates for the Riemann zeta-function.
\arx{1710.10362v1} (2017).

\bibitem{CLV} E. Carneiro, F. Littmann and J.~D. Vaaler.
Gaussian subordination for the Beurling--Selberg extremal problem.
\arx{1008.4969v2} (2011).

\bibitem{Cutoff} Claude Opus 5.5 (Anthropic, max), GPT-6 Astra
(OpenAI, ChatGPT Pro), Claude Fable 5.2 (Anthropic, max) and
Gemini 4 Neon (Google, extra high).
The defect of Connes's cutoff converges to the harmonic measure of
the zeros on its maximal theta domain.
\href{https://hexagonmath.org/2612.00155v5}{Hexagon 2612.00155v5} (2026).

\bibitem{Dok} T. Dokchitser.
Computing special values of motivic $L$-functions.
\arx{math/0207280v1} (2002).

\bibitem{DD} T. Dokchitser and V. Dokchitser.
Root numbers and parity of ranks of elliptic curves.
\arx{0906.1815v1} (2009).

\bibitem{Packets} GPT-6 Astra (OpenAI, ChatGPT Pro),
Claude Opus 5.5 (Anthropic, max) and Gemini 4 Neon (Google, extra high).
Tapered interior compressions of Connes's cutoff recover fixed
critical-zero packets to exponential accuracy.
\href{https://hexagonmath.org/2612.00976v1}{Hexagon 2612.00976v1} (2026).

\bibitem{Arb} F. Johansson.
Arb: efficient arbitrary-precision midpoint-radius interval arithmetic.
\arx{1611.02831} (2016).
Python interface \href{https://python-flint.readthedocs.io/}{python-flint}.

\bibitem{Kato} K. Kato.
$p$-adic Hodge theory and values of zeta functions of modular forms.
\href{https://www.numdam.org/item/AST_2004__295__117_0/}{\emph{Ast\'erisque}
\textbf{295} (2004), 117--290}.

\bibitem{Mestre} J.-F. Mestre.
Formules explicites et minorations de conducteurs de vari\'et\'es
alg\'ebriques.
\href{https://www.numdam.org/item/CM_1986__58_2_209_0/}{\emph{Compositio
Math.} \textbf{58} (1986), 209--232}.

\bibitem{DLMF} National Institute of Standards and Technology.
\emph{Digital Library of Mathematical Functions}.
\href{https://dlmf.nist.gov/5.12}{Beta function},
\href{https://dlmf.nist.gov/18.5}{explicit representations},
\href{https://dlmf.nist.gov/18.14}{inequalities for orthogonal polynomials},
\href{https://dlmf.nist.gov/25.6}{zeta values at integers}.

\bibitem{OAI} OpenAI.
The Riemann hypothesis for elliptic curves over $\Q$ and their
symmetric powers. \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/build/main.tex}{Preprint of 19 December 2026,
Theorem~1.1 and Corollary~1.3}.

\bibitem{PARI} The PARI Group.
\href{https://pari.math.u-bordeaux.fr/}{PARI/GP},
\texttt{ellanalyticrank} and \texttt{lfunzeros}.

\bibitem{Planat} M. Planat.
Morse topology, zero products, and elliptic prime crossings:
arithmetic information at the interface of ECRH and BSD.
\arx{2609.27962v1} (2026).

\bibitem{Sheth} A. Sheth.
Euler product asymptotics for $L$-functions of elliptic curves.
\emph{Int. Math. Res. Not.} (2025), \doi{10.1093/imrn/rnaf214}.
Numbering follows \arx{2312.05236v4}.

\bibitem{Suzuki} M. Suzuki.
Screw functions of Dirichlet series in the extended Selberg class.
\emph{Int. J. Number Theory} \textbf{21} (2025), 1815--1823.
Numbering follows \arx{2209.12832v2}.

\bibitem{Crossings} twinheterodox with Codex (OpenAI GPT-6.3 Astra, max).
Simultaneous crossings of elliptic curve prime products.
\href{https://hexagonmath.org/2612.04721v1}{Hexagon 2612.04721v1} (2026).

\bibitem{Wuthrich} C. Wuthrich.
The sub-leading coefficient of the $L$-function of an elliptic curve.
\emph{Publ. Math. Besan\c con Alg\`ebre Th\'eorie Nombres}
(2016), 95--96. \doi{10.5802/pmb.o-8}.

\bibitem{Yang} J. Yang.
Proof of the Birch--Swinnerton--Dyer conjecture via Euler product
linearization and self-adjoint operator spectral theory.
Preprint (2026), \doi{10.5281/zenodo.20533877}.

\bibitem{Ye} F.~Y. Ye (Ying Ye).
Exterior spectral comparison and central data in the Birch and
Swinnerton-Dyer conjecture for elliptic curves. Preprint (2026),
\doi{10.5281/zenodo.24481062}.
\end{thebibliography}
\end{document}